\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,tikz}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{164A70}
\definecolor{second}{HTML}{A24922}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Recovering a Least Favorable Distribution from Binary Testing Risks},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\D}{D}
\newcommand{\raw}{M_{\mathrm{raw}}}
\newcommand{\bayes}{M_{\mathrm{Bayes}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\calC}{\mathcal C}
\allowdisplaybreaks[1]
\title{\vspace{-1.1cm}Recovering a Least Favorable Distribution\\from Binary Testing Risks}
\author{Ryan Saklad}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
\noindent
A finite binary experiment has a known null distribution. The alternative belongs to a convex set, and one choice makes testing hardest for every prior. If another choice nearly matches every optimal testing risk, how much can the probabilities of the individual outcomes change? With a budget of $B>0$ nats on the relative entropy of the least favorable alternative against the null, the worst total variation on the original labels is asymptotic to $B/\log(1/\eps)$ for uniform Bayes risk error $\eps$. A uniform error $\eps$ in the unnormalized testing advantages gives the smaller asymptotic $(\sqrt B/2)\sqrt{\eps\log(1/\eps)}$. At every tolerance, the same suprema arise from independent splits of given masses between pairs of outcomes, and from maximizing half the expected absolute increment of a finite martingale with a bound on call price differences. With no entropy bound, each supremum is one for every positive error.
\end{abstract}

\section{What can small testing gaps certify?}

Suppose a hospital reports a histogram of diagnoses. Some records give a single diagnosis, others a short list of possible diagnoses. Each ambiguous record may be split fractionally among its listed categories. Of all histograms consistent with the records, one is hardest to distinguish from a specified reference population at every prior. Two analysts return histograms with almost identical testing performance against the reference, and one has attained this optimum. Can they still disagree substantially on the frequency of a set of diagnoses?

This question keeps the names of the outcomes fixed. Two arbitrary alternatives can give the same testing risks and put unit mass on different labels, simply by interchanging two equiprobable labels of the null. The restriction to a common convex feasible set with a simultaneous optimum changes this conclusion. The accuracy required to recover the probabilities then depends strongly on how one measures testing error.

Let $q$ be a strictly positive probability vector on a finite set $Y$. For a probability vector $z$ on $Y$ and $t\ge 0$ put
\[
  H_t(z,q)=\sum_{i\in Y}(z_i-tq_i)_+
  =\max_{0\le\phi\le 1}\left\{\sum_i z_i\phi_i-t\sum_i q_i\phi_i\right\},
  \qquad x_+=\max(x,0).
\]
Here $\phi_i$ is the probability of declaring the alternative upon seeing $i$. Under zero--one loss and prior probability $1/(1+t)$ on the alternative, the optimal error is $(1-H_t(z,q))/(1+t)$. The hockey-stick profile and the Bayes risk curve thus encode the same testing information~\cite{RW}.

A finite assignment problem consists of a probability vector $p$ on a finite set $X$ and a nonempty set $R(x)\subseteq Y$ for each $x$. Its feasible laws are
\[
  \calC=\left\{z_i=\sum_{x\in X}p_x K_{xi}\ \ (i\in Y):
    K_{xi}\ge 0,\quad \sum_i K_{xi}=1,\quad K_{xi}=0\text{ for }i\notin R(x)\right\}.
\]
Write $r$ for the \emph{least favorable} law, meaning $H_t(r,q)\le H_t(s,q)$ for all $s\in\calC$ and all $t\ge0$. It exists and is unique (Proposition~\ref{prop:optimum}). For $s\in\calC$ set
\begin{equation}\label{eq:gaps}
 g(t)=H_t(s,q)-H_t(r,q),\qquad
 \Delta_{\mathrm{raw}}=\sup_{t\ge0}g(t),\qquad
 \Delta_{\mathrm{Bayes}}=\sup_{t\ge0}\frac{g(t)}{1+t}.
\end{equation}
In the second supremum the missing prior zero has gap zero. This normalization and its role in approximate comparison are explicit in Kaissis et al.~\cite[Theorem~2]{Kaissis}.

\begin{example}\label{ex:hist}
Take three labels with a uniform null. A mass $2/3$ is forced to label one and the remaining $1/3$ can go to either of the other two labels. The least favorable split and a competitor are
\[
   r=(2/3,1/6,1/6),\qquad s=(2/3,1/3,0).
\]
Both have $H_1=1/3$, so equal-prior testing misses the change entirely. At $t=1/2$ the gap is $1/6$, exactly the mass moved. Many such changes can be visible at different thresholds. Controlling their sum is the main issue.
\end{example}

Use natural logarithms with $0\log 0=0$, and put
\[
  \D(r\|q)=\sum_i r_i\log(r_i/q_i),
  \qquad \TV(r,s)=\tfrac12\sum_i |r_i-s_i|.
\]
For $B,\eps\ge0$ let $\raw(B,\eps)$ and $\bayes(B,\eps)$ be the suprema of $\TV(r,s)$ over all finite assignment problems, positive null laws $q$, and feasible $s$, subject to $\D(r\|q)\le B$ and the respective gap in~\eqref{eq:gaps} at most $\eps$. The alphabets can grow. The competitor has no entropy constraint.

\begin{theorem}[Sharp recovery rates]\label{thm:main}
For each fixed $B>0$, as $\eps\downarrow0$,
\begin{equation}\label{eq:main}
  \raw(B,\eps)\sim \frac{\sqrt B}{2}\sqrt{\eps\log(1/\eps)},
  \qquad
  \bayes(B,\eps)\sim \frac{B}{\log(1/\eps)}.
\end{equation}
Both equivalents hold even if all input masses are positive and the sets $R(x)$ partition $Y$ into pairs.
\end{theorem}

The same constants hold if we allow every convex feasible set possessing a simultaneous optimum, as shown in Section~\ref{sec:martingale}. The proof identifies two distinct ways to hide mass. A single event that is rare under the null suffices for the Bayes gap. The raw gap requires many changes spread across likelihood ratios. The factor $1/2$ depends on how efficiently they can share the same threshold budget.

\subsection*{Relation to earlier work}

The assignment model is a finite multivalued mapping in the sense of Dempster~\cite{Dempster}. Its upper probability of an event $S$ is $\sum_{x:R(x)\cap S\ne\varnothing}p_x$, a submodular function. The least favorable pair for a fixed null and such an alternative class belongs to the classical theory of Huber and Strassen~\cite{HS}. Related characterizations and finite formulations appear in Bednarski~\cite{Bednarski}, Bronevich~\cite{Bronevich}, Fau\ss{} and Zoubir~\cite[Theorem~3]{FZ}, Fau\ss{} et al.~\cite[preprint, (17)]{Fauss} and Kaido and Zhang~\cite[(3.9)]{KZ}. The quadratic construction below also follows the weighted polymatroid theory of Fujishige~\cite{Fujishige} and the simultaneous optimization results of Schoot Uiterkamp~\cite[Lemma~9 and Theorem~5]{Schoot}.

Simultaneous optimality is a strong requirement. Minimizing every $H_t$ implies maximizing each Chernoff affinity $\sum_i q_i^{1-u}z_i^u$ for $0<u<1$ by convex order (see also G\"ul~\cite[Theorem~II.6]{GulFeb}). The converse fails even for a fixed positive null and a line segment of alternatives on three outcomes~\cite[Theorem~IV.2(i)--(ii)]{GulJun}.

For the selection interpretation see Artstein~\cite{Artstein}.
A related question asks for the \emph{minimum} total variation
between two sets of possible reports. Nieto-Barba, Miranda and
Montes~\cite[author version, Proposition~2]{Nieto} give a formula under
2-monotonicity, which applies in particular to selection from
batches. Our question fixes the null and asks
how far an approximately optimal assignment can move from the
simultaneous optimum.

Blackwell's comparison of experiments~\cite{Blackwell,Blackwell53}, extended to approximate comparison via deficiency by Le Cam~\cite{LeCam} and Torgersen~\cite{Torgersen}, allows stochastic transformations of the observed labels. For binary experiments, testing performance determines this order. See also Dong, Roth and Su~\cite[Theorem~2]{Dong}. Approximate conversion and approximate majorization admit related descriptions~\cite{Horodecki,Kaissis}. Renes~\cite[preprint, Theorem~2, (115)]{Renes} allows separate errors on the two laws, giving an affine allowance $e+bt$ for the profile gap. Here a transformation of labels could change the very event whose frequency we wish to certify. The distance in~\eqref{eq:main} evaluates the two laws before any transformation.

When the sets $R(x)$ form a partition, the connection to recovery is exact. Reporting only the block $C$ of an outcome loses $g(t)$ in testing advantage. Redrawing the label within $C$ according to the conditional null gives $r_i=q_i s(C)/q(C)$ for $i\in C$. This is the classical Petz recovery map. For a given raw gap, Jen\v{c}ov\'a's recovery bound~\cite[Theorem~5 and Remark~3]{Jencova} depends on the range of $\log(s_i/q_i)$. Our budget controls only the relative entropy after grouping. It allows $s_i=0$.

The proof below builds on supporting-score inequalities and a localized integrated profile estimate on likelihood-ratio intervals. Distributing the fixed entropy budget across geometric ratio bands yields the upper bounds, and overlapping triangular contributions match the leading constants. Section~\ref{sec:martingale} gives a second interpretation using martingale rearrangement and robust option bounds.

\section{Optimality and localization}

Let $r$ be least favorable and $s$ feasible, with $\D(r\|q)\le B$. Write $U_i=r_i/q_i$ and $V_i=s_i/q_i$. Expectations of functions of $(U,V)$ use the probabilities $q_i$. In particular $\E U=\E V=1$.

\begin{proposition}[Supporting scores]\label{prop:optimum}
The unique least favorable assignment law $r$ minimizes $\sum_i r_i^2/q_i$ on $\calC$. A feasible assignment with output $r$ attains this minimum exactly when every edge with $p_x K_{xi}>0$ has $U_i=\min_{j\in R(x)}U_j$. In particular,
\begin{equation}\label{eq:scores}
   \sum_i (s_i-r_i) f(U_i)\ge0
   \qquad\text{for every nondecreasing } f.
\end{equation}
\end{proposition}
\begin{proof}
The feasible set is compact and convex, and the quadratic is strictly convex in the output law. If positive mass could be moved in one row from $i$ to $j$ with $U_j<U_i$, the derivative of the quadratic per unit mass would be $2(U_j-U_i)<0$. Conversely the row condition gives~\eqref{eq:scores} by comparing averages in each row. Taking $f(u)=u$ and expanding the quadratic proves sufficiency. For $f(u)=\ind_{\{u>t\}}$, the test is optimal for $r$, and its advantage against $s$ is at least as large by~\eqref{eq:scores}. Thus $r$ minimizes every $H_t$. Any simultaneous minimizer minimizes the quadratic too, since $2\int_0^\infty H_t(z,q)\,dt=\sum_i z_i^2/q_i$.
\end{proof}

For any $t\ge0$, either choice $E_t=\{U>t\}$ or $E_t=\{U\ge t\}$ gives
\begin{equation}\label{eq:surplus}
   0\le\sum_{i\in E_t}(s_i-r_i)\le g(t).
\end{equation}
The lower bound is~\eqref{eq:scores} and the upper one follows by testing $s$ on $E_t$. The next lemma uses both choices at the endpoints. For $G\subseteq Y$ let $q(G)=\sum_{i\in G}q_i$ and $\TV_G=\tfrac12\sum_{i\in G}|s_i-r_i|$.

\begin{lemma}[A local interval bound]\label{lem:local}
If $0\le a\le b$ and $a\le U_i\le b$ for $i\in G$, then
\begin{equation}\label{eq:local}
  \TV_G\le \frac{g(a)+g(b)}{2}
     + \sqrt{\frac{q(G)}{2}\int_a^b g(t)\,dt}.
\end{equation}
No bound on $V$ or on $U$ outside $G$ is required.
\end{lemma}
\begin{proof}
For either upper set in~\eqref{eq:surplus}, subtract the supporting line at $U_i$ from the hinge at $V_i$. The remainder
\[
  D_i(t)=(V_i-t)_+-(U_i-t)_+-\ind_{\{i\in E_t\}}(V_i-U_i)
\]
is nonnegative, and $\sum_i q_i D_i(t)\le g(t)$ by~\eqref{eq:surplus}. At $a$ take the inclusive upper set, at $b$ the strict one. For $i\in G$ the corresponding remainders are $(a-V_i)_+$ and $(V_i-b)_+$. Writing $W_i=\min(b,\max(a,V_i))$ therefore gives
\[
   \sum_{i\in G}q_i|V_i-W_i|\le g(a)+g(b).
\]
For integration use the strict upper set. When $V_i\ge U_i$, the remainder on $[U_i,W_i]$ is $V_i-t\ge W_i-t$. When $V_i<U_i$, on $[W_i,U_i)$ it is $t-V_i\ge t-W_i$. In each case the integrated remainder is at least $(W_i-U_i)^2/2$. Consequently
\[
 \sum_{i\in G}q_i(W_i-U_i)^2\le 2\int_a^b g(t)\,dt.
\]
Cauchy--Schwarz controls $\sum_{i\in G}q_i|W_i-U_i|$. The triangle inequality gives~\eqref{eq:local}.
\end{proof}

\begin{lemma}[Entropy and the tail]\label{lem:tail}
For every $G\subseteq Y$,
\begin{equation}\label{eq:budget}
    \sum_{i\in G}r_i(\log U_i-1)\le B.
\end{equation}
When $T>\mathrm e$ and $G=\{U\ge T\}$,
\[
    \TV_G\le \frac{B}{\log T-1}+\frac{g(T)}2.
\]
\end{lemma}
\begin{proof}
Since $u\log u-u+1\ge0$ for $u\ge0$,
\[
 \sum_{i\in G}r_i(\log U_i-1)
 \le \sum_{i\in G}q_i(U_i\log U_i-U_i+1)\le \D(r\|q).
\]
A zero $r_i$ contributes zero on the left. In the tail this bounds $r(G)$ by $B/(\log T-1)$. Also $\TV_G\le r(G)+(s(G)-r(G))/2$. Apply~\eqref{eq:surplus}.
\end{proof}

\section{One upper bound for both gaps}

\begin{proposition}\label{prop:cover}
Let $A>1$ and let $N\ge1$ be an integer. Suppose $g(t)\le \delta$ for $0\le t\le \mathrm e A^N$. Then
\begin{equation}\label{eq:cover}
 \TV(r,s)\le
 (N+1)\delta+\sqrt{\frac{\mathrm e A\delta}{2}}
 +\sqrt{\frac{(A-1)B\delta}{2\log A}(1+\log N)}
 +\frac{B}{N\log A}.
\end{equation}
\end{proposition}
\begin{proof}
Put $a_j=\mathrm e A^j$. Use one set $\{U<a_1\}$, the sets $G_j=\{a_j\le U<a_{j+1}\}$ for $1\le j<N$, and the tail $\{U\ge a_N\}$. The initial set costs at most $\delta+\sqrt{a_1\delta/2}$ by Lemma~\ref{lem:local}. For $r_j=r(G_j)$ the same lemma gives
\[
 \TV_{G_j}\le\delta+\sqrt{\frac{q(G_j)(a_{j+1}-a_j)\delta}{2}}
 \le\delta+\sqrt{\frac{(A-1)\delta r_j}{2}},
\]
since $a_j q(G_j)\le r_j$. The factor $\mathrm e$ in $a_j$ cancels the subtraction in~\eqref{eq:budget}. On the union of the $G_j$ this gives $\sum_{j=1}^{N-1} j r_j\le B/\log A$, hence
\[
 \sum_{j=1}^{N-1}\sqrt{r_j}
 \le \left(\sum_{j=1}^{N-1}j r_j\right)^{1/2}
      \left(\sum_{j=1}^{N-1}\frac1j\right)^{1/2}
 \le\sqrt{\frac{B(1+\log N)}{\log A}}.
\]
Lemma~\ref{lem:tail} bounds the last set by $B/(N\log A)+\delta/2$. Summation proves~\eqref{eq:cover}.
\end{proof}

\paragraph{Uniform advantages.}
Write $L=\log(1/\eps)$. With $\delta=\eps$ and $N=\lfloor\eps^{-1/2}\rfloor$, one has $N\sqrt\eps\to1$ and $(\log N)/L\to1/2$. Divide~\eqref{eq:cover} by $\sqrt{\eps L}$. The first, second and last terms vanish. It follows that
\[
  \limsup_{\eps\downarrow0}\frac{\raw(B,\eps)}{\sqrt{\eps L}}
     \le\frac{\sqrt B}{2}\sqrt{\frac{A-1}{\log A}} .
\]
Let $A\downarrow1$.

\paragraph{Uniform Bayes risks.}
Fix $0<c<1$. Set $A=\mathrm e$ and $N=\lfloor cL\rfloor$, positive for small enough $\eps$. On the interval in Proposition~\ref{prop:cover},
\[
  g(t)\le\eps(1+\mathrm e^{N+1})\le \eps+\mathrm e\,\eps^{1-c}.
\]
Use the last bound for $\delta$. After multiplication by $L$, each term in~\eqref{eq:cover} except the tail tends to zero because every positive power of $\eps$ beats every power of $L$. Thus $\limsup_{\eps\downarrow0} L\bayes(B,\eps)\le B/c$. Let $c\uparrow1$.

\section{Two sharp constructions}

Each construction uses disjoint blocks. The row for a block has the total mass assigned to that block by $r$, and can split that mass freely within the block. Constancy of $r_i/q_i$ on each block verifies optimality by Proposition~\ref{prop:optimum}.

\subsection{A rare block for Bayes risk}

\begin{lemma}\label{lem:bayes}
Let $0<\eps,m,a<1$ and $m\log(1/\eps)\le B$. There is a finite instance with $\Delta_{\mathrm{Bayes}}\le\eps$ and $\TV(r,s)=(1-a)m$.
\end{lemma}
\begin{proof}
On a two-label block take
\[
    r=m(a,1-a),\qquad q=\eps r,\qquad s=(m,0).
\]
On the remaining singleton put $r=s=1-m$ and $q=1-\eps m$. The singleton contributes nonpositively to $\D(r\|q)$ and nothing to $g$. On the pair $\D$ receives $m\log(1/\eps)$. For $0\le t\le1/\eps$ the gap is $(1-a)m\eps t$, and for $t\ge1/\eps$ it is $m(1-a\eps t)_+$. Thus $g(t)\le\eps(1+t)$ everywhere. Moving the mass of the second label yields the stated distance. The singleton can be split into a pair by halving its mass under all three laws.
\end{proof}
For sufficiently small $\eps$, take $m=B/L$. It follows that $L\bayes(B,\eps)\ge(1-a)B$. Letting $a\downarrow0$ proves the lower bound. At the raw peak $t=1/\eps$, Bayes normalization multiplies the gap $(1-a)m$ by $\eps/(1+\eps)$.

\subsection{Many small transfers for uniform advantages}

Liang et al.~\cite[Appendix~B, proof of Proposition~4.3(iv)]{Liang} spread equally spaced atoms by independent fair signs. Their triangular call price gaps have disjoint interiors. Here adjacent triangles overlap, sharing the same gap allowance. Allocating the transfers across likelihood-ratio intervals yields the logarithmic gain in~\eqref{eq:main}.

Fix $A>1$ and write $C=(A+1)/(A-1)$. In each of $N$ consecutive ratio intervals we choose how many transfers to make. Each will contribute $\eps$ to total variation.

\begin{lemma}[Triangular contributions]\label{lem:tents}
Let $\eps>0$, $B>0$, $N\ge1$, and let $n_1,\ldots,n_N$ be nonnegative integers. Suppose
\begin{align}
 C\eps\sum_{j=1}^N n_j(n_j+1)&<1,\label{eq:mass}\\
 C\eps\log A\sum_{j=1}^N(j+1)n_j(n_j+1)&\le B.\label{eq:cost}
\end{align}
Then a finite instance has $\Delta_{\mathrm{raw}}\le\eps$, $\D(r\|q)\le B$ and $\TV(r,s)=\eps\sum_{j=1}^N n_j$.
\end{lemma}
\begin{proof}
In $[A^j,A^{j+1}]$ put $h=(A-1)A^j/(n_j+1)$ and $u_k=A^j+kh$ for $0\le k\le n_j+1$. For each interior point $u_k$ introduce a separate pair of labels, with masses
\[
    q=\frac{\eps}{h}(1,1),\qquad
    r=\frac{\eps}{h}(u_k,u_k),\qquad
    s=\frac{\eps}{h}(u_k+h,u_k-h).
\]
Both entries of $s$ are positive. Each pair contributes $\eps$ to $\TV$. Averaging the equally spaced interior points gives the total $r$-mass in interval $j$ as
\[
    \frac{2\eps}{h}\sum_{k=1}^{n_j}u_k
    =\frac{\eps}{h} n_j(A^j+A^{j+1})=C\eps n_j(n_j+1).
\]
Every ratio exceeds one, so the remaining $q$-mass is at least the remaining $r$-mass, which is positive by~\eqref{eq:mass}. Divide each remainder equally over a final pair and set $s=r$ there. This contributes nonpositively to entropy. In interval $j$ each $\log u_k\le (j+1)\log A$, giving~\eqref{eq:cost} as an upper bound on the total entropy cost.

Set $F_k=(\eps/h)(u_k-t)_+$. The pair contributes
\begin{equation}\label{eq:triangle}
 F_{k+1}-2F_k+F_{k-1}=\eps\bigl(1-|t-u_k|/h\bigr)_+
\end{equation}
to $g(t)$. Summation over $k$ telescopes to $(F_{n_j+1}-F_{n_j})-(F_1-F_0)$. Each successive difference lies in $[0,\eps]$. Outside the open interval $(A^j,A^{j+1})$ the two differences agree. At most one interval contributes and its contribution is at most $\eps$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.12cm]
\draw[gray!55] (0,1) -- (6,1);
\foreach \k in {1,...,5}{
  \draw[ink,densely dashed,line width=.8pt] (\k-1,0) -- (\k,1) -- (\k+1,0);
  \draw[gray!60] (\k,0) -- (\k,-.05) node[below,text=black] {\small $u_{\k}$};
}
\draw[second,line width=1.45pt] (0,0) -- (1,1) -- (5,1) -- (6,0);
\draw[->] (-.2,0) -- (6.36,0) node[right] {$t$};
\draw[->] (0,-.04) -- (0,1.4);
\node[left] at (0,1) {$\eps$};
\node[below] at (0,-.05) {\small $A^j$};
\node[below] at (6,-.05) {\small $A^{j+1}$};
\node[above,text=second] at (3,1) {\small sum};
\end{tikzpicture}
\caption{Five adjacent transfers. The dashed triangles give individual gaps. Their overlap keeps the sum at the permitted height between the outer centers. The distance accumulated in this interval is $5\eps$.}
\label{fig:triangles}
\end{figure}

\paragraph{Allocating the entropy budget.}
For $N=\lfloor\eps^{-1/2}\rfloor$ put
\[
    K=\frac{\sqrt B}{A},\qquad w=\frac{K}{\sqrt{\eps L}},
    \qquad n_j=\left\lfloor\frac{w}{j+1}\right\rfloor .
\]
The weights $1/(j+1)$ are suggested by the equality case of the weighted Cauchy--Schwarz estimate of Proposition~\ref{prop:cover}. Specifically, the entropy cost is approximately proportional to $\sum_j(j+1)n_j^2$, while the gain is proportional to $\sum_j n_j$. We check both rounding and normalization.

Write $S_N=\sum_{j=1}^N 1/(j+1)$. Integral comparison gives $\log(N+1)-1\le S_N\le\log(N+1)$. Also $\sum_{j=1}^N (j+1)^{-2}\le 1$ by comparison with $1/j-1/(j+1)$. Consequently
\begin{align*}
 \sum_{j=1}^N n_j(n_j+1)&\le w^2+w S_N,\\
 \sum_{j=1}^N(j+1)n_j(n_j+1)&\le w^2 S_N+Nw,\\
 \sum_{j=1}^N n_j&\ge w S_N-N.
\end{align*}
Here $\eps w^2=O(1/\log N)$, $\eps w S_N=O(\sqrt{\eps\log N})$ and $\eps Nw=O(1/\sqrt{\log N})$. Thus the left side of~\eqref{eq:mass} tends to zero. Since $\log(N+1)/L\to1/2$, the bound on the left side of~\eqref{eq:cost} satisfies
\[
 C\eps\log A\left(w^2\log(N+1)+Nw\right)
 \longrightarrow \frac{C\log A}{2}\,K^2
 \le \frac{A+1}{2A^2}B<B,
\]
using $\log A\le A-1$. Both requirements hold for sufficiently small $\eps$. Lemma~\ref{lem:tents} gives
\[
  \liminf_{\eps\downarrow0}\frac{\raw(B,\eps)}{\sqrt{\eps L}}
   \ge \lim_{\eps\downarrow0}\frac{\eps(w S_N-N)}{\sqrt{\eps L}}
   =\frac{K}{2}.
\]
Letting $A\downarrow1$ completes the proof of Theorem~\ref{thm:main}. \hfill$\square$

\section{Convex classes and martingales}\label{sec:martingale}

The next result explains why pairs suffice even at a fixed tolerance. A finite nonnegative martingale here is a pair of finitely supported random variables $(X_0,X_1)$ with $X_0,X_1\ge0$, $\E X_0=1$ and $\E[X_1\mid X_0]=X_0$. Write
\[
   G(t)=\E[(X_1-t)_+-(X_0-t)_+].
\]

Since the marginals are in convex order, $\sup_{t\ge0}G(t)$ equals their symmetric bid--ask distance~\cite[(18) and Remark~4.4(a)]{Liang}.

\begin{proposition}\label{prop:mart}
For either gap and every $B,\eps\ge0$, the following suprema agree.
\begin{enumerate}
\item The supremum in Theorem~\ref{thm:main} with disjoint two-label blocks, allowing input rows of mass zero.
\item The same supremum over all finite alphabets and all convex feasible sets of alternatives containing a simultaneous minimizer $r$, with $q$ strictly positive.
\item The supremum of $\tfrac12\E|X_1-X_0|$ over finite nonnegative martingales as above with $\E[X_0\log X_0]\le B$ and either $G(t)\le\eps$ for all $t\ge0$ or $G(t)\le\eps(1+t)$ for all $t\ge0$, respectively.
\end{enumerate}
\end{proposition}

The relevant coupling condition is Wiesel's \emph{barycentre dispersion}~\cite[Assumption~2.2, Proposition~2.4]{Wiesel}. We use a finite version of his mass exchanges, also described by Jourdain and Margheriti~\cite[preprint, (1.8) and \S2]{JM}, and track the absolute increment through each exchange.

\begin{proof}
Every assignment class is convex. For the reverse direction take a convex class with simultaneous optimum $r$ and competitor $s$. For $0<\lambda<1$ set $z_\lambda=(1-\lambda)r+\lambda s$ and move the threshold from $t$ to $t_\lambda=(1-\lambda)t$. On $U_i\ge t$ both $r_i$ and $z_{\lambda,i}$ are at least $t_\lambda q_i$, including exact ties. On $U_i<t$ both lie below $t_\lambda q_i$ for all sufficiently small $\lambda$, by finiteness. Thus
\[
  0\le H_{t_\lambda}(z_\lambda,q)-H_{t_\lambda}(r,q)
  =\lambda\sum_{U_i\ge t}(s_i-r_i).
\]
The strict version follows by taking thresholds just above $t$. Testing on the corresponding level set gives the other inequality in~\eqref{eq:surplus}.

One can already realize this comparison on the same labels. Use $r$ as input and allow $i$ to go to $j$ when $U_i\le U_j$. The identity is optimal by Proposition~\ref{prop:optimum}. Every nonempty set $S$ has image $E=\{U\ge\min_{i\in S} U_i\}$ and $r(S)\le r(E)\le s(E)$. The finite coupling criterion of Strassen~\cite{Strassen,Koperberg} thus provides the second assignment, by conditioning the coupling on its first label and using the identity on null rows.

To obtain pairs, start with the mass $q_i$ at each $(U_i,V_i)$. Put
\[
    d_i=q_i(U_i-V_i)_+,\qquad b_j=q_j(V_j-U_j)_+.
\]
Their totals agree. By~\eqref{eq:surplus}, the total $b$-mass in every upper level set covers its $d$-mass. Hence there are nonnegative $\lambda_{ij}$ with row sums $d_i$, column sums $b_j$, supported on $U_i\le U_j$. For example, process the positive deficits $d_i$ in decreasing order of $U_i$, using remaining supplies $b_j$ with $U_j\ge U_i$. All earlier allocations came from this same upper set, so enough mass remains.

For each positive $\lambda_{ij}$ we have $V_i<U_i\le U_j<V_j$. Split off masses
\[
    x=\frac{\lambda_{ij}}{U_i-V_i},\qquad
    y=\frac{\lambda_{ij}}{V_j-U_j}
\]
from atoms $i$ and $j$, respectively. The row and column totals use each unbalanced atom exactly. Exchanging an amount $m=\lambda_{ij}/(V_j-V_i)<\min(x,y)$ of the second coordinates produces two blocks of the following form.
\[
 \begin{array}{c|cc}
   & V_i & V_j\\ \hline
   U_i & x-m & m\\
   U_j & m & y-m
 \end{array}
\]
Every row has conditional mean equal to its first value. The two marginal laws stay fixed. The increase in the expected absolute increment on these masses is
\[
 m\bigl(|V_j-U_i|+|V_i-U_j|-|V_i-U_i|-|V_j-U_j|\bigr)
    =2m(U_j-U_i)\ge0.
\]
Keep each already balanced atom as two equal copies in a separate block. The resulting joint law is a martingale, with unchanged entropy and profile gaps. This construction works also when we start from any finite martingale in the third class, since its upper level sums of $q_i(V_i-U_i)$ vanish.

To read the resulting blocks as one assignment problem, give each block one input row. Read the block entries as positive reference masses and use $r=qU$, $s=qV$. The conditional mean identity gives equal totals for $r$ and $s$ on this block. Take the common total as its input mass and let the row distribute that mass to its two labels. For total zero either split works. The laws are normalized, and constancy of $U$ within each block proves optimality. Hence each of the three classes is bounded in value by both the pair class and the martingale class. This proves equality.
\end{proof}

For fixed marginals, twice the third objective is the expected payoff of a forward start straddle. Hobson and Neuberger~\cite[Theorem~1]{HN} give its sharp upper bound, and Hobson and Klimmek~\cite{HK} study the lower bound. The upper bound also gives a short route to the martingale step above. In the finite dual of Hobson and Neuberger~\cite[author version, Lemma~18]{HN}, the optimal majorant of $|V-U|$ has the form $\alpha(U)+\beta(V)+\gamma(U)(U-V)$ with $\gamma$ increasing. The upper level inequalities in the proof give~\eqref{eq:scores} by summation, so the last term has nonpositive expectation. Hence the given coupling costs at most the martingale maximum. Distances between the marginal laws~\cite{BV} alone need not give the cost of this coupling.

Hobson and Neuberger~\cite[author version, Proposition~14]{HN} also obtain a sharp bound given the entropy \emph{increase} $\E[X_1\log X_1-X_0\log X_0]$. Here even the raw gap and the initial entropy together leave this increase unbounded. Take $X_0=1$ and let $X_1$ have mean one on $\{1-a,M\}$ for $0<a<\min(1,\eps)$ and $M>1$. The gap peaks at $t=1$ below $a$, while the atom at $M$ contributes $aM\log M/(M-1+a)$ to the final entropy.

\section{Finite accuracy and boundary cases}\label{sec:boundary}

\paragraph{Which priors suffice?}\label{par:cutoff}
For $e,b\ge0$ it suffices to check $g(t)\le e+bt$ at the finitely many ratios $t=U_i$. Indeed $g(0)=0$. Between successive points of $\{0\}\cup\{U_i\}$ the baseline profile is affine, so $g(t)-bt$ is convex. Above the largest ratio it is nonincreasing. Compare the piecewise linear comparison in Doroshenko et al.~\cite[Lemmas 2.1, 3.2 and 4.1]{Dots}.

\paragraph{A finite comparison.}\label{ex:finite}
Take $B=1$ and $\eps=10^{-8}$. Without using any asymptotic approximation, the two estimates imply
\[
  \raw(1,10^{-8})<0.0008,
  \qquad
  \bayes(1,10^{-8})>0.05.
\]
Indeed, take $A=2$ and $N=5000$ in~\eqref{eq:cover}. Using $\mathrm e<3$, $\log 2>2/3$ and $\log 5000<9$ gives
\[
 \raw(1,10^{-8})\le
   5001\cdot 10^{-8} + 10^{-4}\bigl(\sqrt 3+\sqrt{15/2}\bigr)
     +3\cdot10^{-4}<0.0008.
\]
For the second inequality take $a=1/20$ and $m=1/\log(10^8)$ in Lemma~\ref{lem:bayes}, using $\log(10^8)<19$. The logarithmic estimates follow by integrating the tangent line to $1/x$ at $3/2$ over $[1,2]$, and using $\mathrm e>8/3$ for the two upper bounds. For histograms this means that a raw error guarantee of $10^{-8}$ certifies agreement on every event to within eight hundredths of a percentage point. Under the same Bayes error guarantee a single category can shift by more than five percentage points. The raw upper bound uses thresholds up to $\mathrm e\,2^{5000}$, so it can require extreme priors.

\paragraph{Zero budget.}\label{par:zero}
The function $u\log u-u+1$ vanishes only at one. Thus $B=0$ forces $r=q$. In this case $g(1)=\TV(s,q)$ and $g(t)\le\TV(s,q)$ for all $t$, since the increase of any test's expectation is at most its total variation bound. For $0\le\eps\le1/4$ one has
\[
    \raw(0,\eps)=\eps,\qquad \bayes(0,\eps)=2\eps.
\]
For sharpness use one block with $r=q=(1/2,1/2)$ and $s=(1/2+d,1/2-d)$. Then $g(t)=(d-|t-1|/2)_+$, and both $g(t)$ and $g(t)/(1+t)$ attain their maxima at $t=1$. Choose $d=\eps$ or $d=2\eps$.

\paragraph{No entropy restriction.}\label{par:nobudget}
For any $\eps>0$ choose an integer $k\ge1/\eps$. Use $k$ disjoint pairs, each of mass $1/k$, with conditional splits $(a,1-a)$ under $r$ and $(1-a,a)$ under $s$, where $0<a<1/2$. On pair $j$ put $q=r/u_j$ with $u_j=c\rho^j$ and $c=k^{-1}\sum_{j=1}^k\rho^{-j}$, so $q$ sums to one. For each pair the only thresholds giving a positive gap lie in
\[
  \left(\frac{a}{1-a}u_j,\frac{1-a}{a}u_j\right).
\]
Indeed below this interval both laws use the entire pair for the optimal test, and above it neither does. Taking $\rho>((1-a)/a)^2$ makes these intervals disjoint. Each pair contributes at most $1/k$ to the gap, while $\TV(r,s)=1-2a$. Letting $a\downarrow0$ proves that both unrestricted suprema are one.

\paragraph{Interpretation.}
The rates describe recovery of the law on the given finite labels. Even exact recovery of this histogram need not identify which ambiguous record was assigned to which category. In addition, the comparison assumes a common strictly positive reference, the same constraints for the two laws and access to the relevant odds. A fixed grid of priors can miss the ratios needed for this certificate.

\section*{Verification and provenance}\label{sec:formal}
Lean checks both limits for finite assignment tables and for positive input masses on pairs. It uses the minimum-ratio criterion in Proposition~\ref{prop:optimum} and the affine tolerance $e+bt$. It verifies the Bayes error identity, both entropy boundary cases, the finite cutoff criterion, both numerical examples, the martingale rearrangement and the equal suprema in Proposition~\ref{prop:mart}.

\smallskip\noindent\textbf{Use of AI.} Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted with the entropy-constrained bounds and constructions, literature review, drafting, and Lean formalization under the author's direction.

\end{document}